\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{array,booktabs,xcolor,fancyhdr,needspace}
\definecolor{ink}{HTML}{173B5D}
\definecolor{action}{HTML}{00685F}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=action,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Yangcheng Li},pdftitle={Quantum Reconstruction from One Elementary Interaction},pdfsubject={Independent fluctuations, exact control and quantum instruments},pdfdisplaydoctitle=true}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\lin}{\operatorname{span}}
\newcommand{\Herm}{\operatorname{Herm}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\fg}{\mathfrak g}
\newcommand{\End}{\operatorname{End}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\PU}{\mathrm{PU}}
\newcommand{\HH}{\mathcal H}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\bn}{\omega_n}
\newcommand{\G}{\mathcal G}

\title{\vspace{-1.6em}\bfseries Quantum Reconstruction from\\[.18em] One Elementary Interaction}
\author{Yangcheng Li\\[.3em]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou, China\\[.15em]
\small Correspondence\enspace\href{mailto:liyc@m.scnu.edu.cn}{\texttt{liyc@m.scnu.edu.cn}}}
\date{}
\begin{document}
\maketitle
\thispagestyle{plain}
\vspace{-1.2em}
\begin{abstract}

A joint detector can reveal the loss of a signal prepared by
two independent sources even when all product detectors miss it at
first order. For a continuous channel semigroup on a pair, we prove
that nonnegative initial derivatives of all joint mean squares force
the span of products to be invariant and the motion on it to be
isometric. We give a finite list of sufficient signs. The joint test,
two returned settings, irreducibility of the local motions and a
marginal response can all be tested at two positive delays of irrational
ratio. Every finite commensurate schedule can miss a hidden transfer.
In a finite-dimensional causal theory with a readable bit and a
generating system, we also require that preparations built from
independent inputs and the interaction span the state spaces at
unbounded widths. Under the joint test this global condition is
equivalent to local tomography. Together the conditions characterize
complex quantum theory on the given types, with exact finite
implementation of every quantum instrument using continuously
selectable times. We also determine the optimal worst-direction
gain of a fixed prediction rule using the calibrated sources.
\end{abstract}

\section{What can one interaction supply?}\label{intro}

Consider a device with two ports and a variable running time. With one input
held in a suitable state, the device changes the other input and returns
the setting intact. Reversing the roles of the ports gives a second
motion. Running the same device on two freely chosen inputs can reveal
an interaction between them. We ask when these experiments determine
both the state space of a single system and the rules for combining and
controlling many systems.

There is an obstacle even at the first instant. A variation prepared by
two independent sources might start to move into directions undetectable
by any pair of local measurements. A detector sensitive only to the new
directions initially sees a signal of order $t$, whose square has zero
derivative at the origin. To detect this motion at first order we
combine the detector with a score already present at time zero. Our
criterion uses precisely these cross terms. A one-sided inequality
for all scores forces simultaneous stationarity of their second moments.

A joint measurement can test for loss of an independently prepared
signal. It need not reveal the reach of the sources. For this we assume a spanning property of preparations on
arbitrarily large registers. Section~\ref{examples} gives two settings
of the same Hamiltonian that separate these requirements. In one case
the joint test succeeds but part of the register cannot be prepared
by the specified circuits. In the other, the circuits prepare a spanning
set and every product score passes, yet a joint score decreases.

\paragraph{Relation to earlier work.}
Masanes et al.\ \cite{unit} use an information unit with a
nontrivial interaction, continuous reversibility and local tomography.
Our requirement that each type be a factor of a power is stronger
than reversible encoding into a power. We specify what must be
preparable across widths and test a particular contact.
De la Torre et al.\ \cite{localstructure} derive global restrictions
from quantum local systems with reversible interactions. Krumm and
M\"uller \cite{balls} examine reversible computation on systems with
ball state spaces. Giannelli and Chiribella \cite{collision} obtain
local dynamics from repeated weak collisions using universality
and stationarity on identical inputs.
Here two settings implement local motions at
finite times. We test how these motions act on state differences. We derive
the shape of the elementary state space and reversibility of the
pair contact.

Homogeneity is central to several operational reconstructions
\cite{nak,ordinary}. Barnum, Ududec and van de Wetering \cite{buw}
derive Jordan structure from homogeneity and transitivity on pure
states. We obtain a consistent inner product on all powers from
independent sources. A contact with one extra system then gives a
family of infinitesimal maps closed under adjoints in this inner
product. This supplies homogeneity and self-duality without a
pure-state orbit hypothesis such as the one studied in \cite{orbit}.
We use the classical classification of symmetric cones \cite{fk}
and a rank comparison related to \cite[Theorem~54 and Appendix~A.2]{buw}
and \cite[Props.~7.1--7.2]{niest}. For a different link between
irreducibility, symmetry and self-duality see \cite{wilce}.

\paragraph{Which observations enter the reconstruction?}
Our contribution starts with a one-sided test of joint second
moments for a semigroup. The proof uses elementary positivity and
bounded powers. In particular it determines what the test certifies
even when the product span is a proper subspace. Theorem~\ref{sampling} gives the
exact timing alternative and Section~\ref{alias} gives the obstruction
to commensurate sampling. Section~\ref{curvature} compares this test
with the log-determinant criterion for product probabilities
\cite{curvature}. The reconstruction requires neither a measured
replay ratio \cite{clock} nor a polynomial test on purifiable
marginals \cite{ranktest}. Random sequences enter in
Section~\ref{prediction}, where we ask how much a fixed prediction
rule gains from the source calibration.

\section{The experiment and its scope}\label{setting}

\subsection{Operational assumptions}
We use the following finite-dimensional causal setting, with terminology
as in \cite[Appendix A]{nak}. A system type $X$ has a closed pointed
generating cone $C_X$ in a finite-dimensional real space $V_X$.
Its deterministic effect $u_X$ is unique. Each point of the compact
base $\Omega_X=\{x\in C_X:u_X(x)=1\}$ is an available preparation,
including on composites. A pure state is an extreme
point of the base.

A branch of a finite instrument is an event. On states it acts by a
positive linear map, with the normalization of the output giving its
probability. The sum over the branches is a deterministic channel.
Effects have trivial output. Physical effects separate states and hence
span the dual space. Each effect occurs in a binary test by grouping
the other outcomes. Some type admits two preparations distinguished
perfectly by one such test. We use this last assumption to read
classical flags in the implementation of instruments.

The trivial type, finite sequential and parallel compositions, discards,
coarse-graining, control conditioned on earlier outcomes and finite
classical randomization at arbitrary probabilities are allowed. Parallel
composition is bilinear on events, obeys interchange and factors
probabilities on independent inputs, with $u_{XY}=u_X\otimes u_Y$.
Reordering and regrouping are natural reversible identifications.
Events are identified by their action in all experiments with arbitrary
untouched references. Their isolated actions alone need not determine
the extensions. An actual instrument has a finite implementation of
all branches together at the prescribed probabilities. No closure
of the set of available operations is assumed.

Fix a nontrivial type $A$ called a \emph{wire}. Every type is assumed
to be a factor of some power $A^n$. Thus some $Y$ admits an actual
reversible identification $XY\simeq A^n$ with an inverse channel,
the identities holding also in the presence of references.
Write
\[
 V=V_A,\qquad u=u_A,\qquad W=\ker u,\qquad
 V_n=V_{A^n},\quad u_n=u_{A^n},\quad W_n=\ker u_n .
\]
We use $C_n,\Omega_n$ similarly. Products respect linear relations
between isolated preparation vectors even before tomography. Indeed
a joint effect with a fixed state at the other input induces a
physical effect on the first system. It respects these relations,
and joint effects separate joint states. Repeat in the other slot.
The canonical linear product map
$i_n:V^{\otimes n}\to V_n$ is injective, since independent effects
span the dual of the domain and factor on products. We usually
suppress it and write $i=i_2$. Local tomography means that products
of local outcomes separate joint states for every pair of types.
Equivalently, each canonical two-factor injection is onto.

\subsection{Independent fluctuations and joint scores}
A contact is a family of actual channels $T_t$ on $AA$, $t\ge0$.
On the isolated pair we assume continuity, $T_0=I$ and
$T_{s+t}=T_sT_t$. Thus $T_t=e^{tL}$ there. The same contact can be
placed on any ordered pair of wires. There is no initial assumption
about the continuity of a placement with spectators. Derivatives at
zero are right derivatives.

Choose a blank $\omega\in\Omega_A$ and a finite spanning list of
$W$ of the form $(p_j-q_j)/2$ for normalized $p_j,q_j$. Draw a vector
$\xi$ from the blank and this list with strictly positive probabilities.
Use an independent draw $\xi'$ with the same law at the other port.
For every signed score $a\in V_2^*$ require
\begin{equation}\label{current}
 \boxed{\quad
 J(a):=\left.\frac{d}{dt}\right|_{0+}
       \E\big[(aT_t i(\xi\otimes\xi'))^2\big]\ \ge 0 .
 \quad}
\end{equation}
The double blank is retained. This uncentred second moment includes the
normalization direction.

Each signed score is a finite real combination of physical outcome rows,
possibly joint. For example the signal from two half differences is
one quarter of a signed sum of four probabilities for product inputs.
One squares the resulting mean signal for each pair of draws, then
averages over the draws. Two independent trials at the same settings
can estimate a square without squaring a single random outcome. 
It suffices to impose \eqref{current} on physical binary
outcomes. For $a=\sum_j c_j f_j$ in physical rows, take
$C=\sum_j|c_j|>0$. Select test $j$ with probability $|c_j|/C$.
On a yes result accept with probability $(1+\operatorname{sgn} c_j)/2$,
and on a no result accept with probability $1/2$. The two outcome rows are
$b_\pm=u_2/2\pm a/(2C)$. Normalization gives $J(u_2)=0$, hence
\[
                  J(b_+)+J(b_-)=J(a)/(2C^2).
\]
Thus one binary test per signed score suffices if both outcomes
are used. Some tests may require a joint measurement.

\subsection{What the same device must do}
\paragraph{Two returned settings.}
For states $\eta,\zeta\in\Omega_A$ and linear maps $D,E$ on $V$, require
for every $v\in V$
\begin{equation}\label{returns}
 L(v\otimes\eta)=Dv\otimes\eta,\qquad
 L(\zeta\otimes v)=\zeta\otimes Ev .
\end{equation}
These are equalities on the full pair. Exponentiation gives product
outputs for all times. Supplying a fresh setting and discarding it
realizes the two channels $e^{tD},e^{tE}$. In particular $D,E$ map into
$W$. No inference about returning a setting in the presence of arbitrary
correlations is needed at this point.

\paragraph{Local mixing.}
We require joint real irreducibility,
\begin{equation}\label{mix}
 \text{$D|_W,E|_W$ have no common proper nonzero real invariant subspace.}
\end{equation}
An alternative test uses the semigroup $\mathcal R$ of finite words in
these two local motions at nonnegative times, including the identity.
One asks for a map $B$ in the closed convex hull of their restrictions
to $W$ such that
\begin{equation}\label{contrast}
 \rank B=1,\qquad
 \lin\{gz:g\in\mathcal R\}=W\quad
             \text{for a nonzero }z\in\im B .
\end{equation}
Thus randomizing local motions can leave a single contrast, and varying
that contrast spans all differences. The closure refers only to matrices
on the wire.

\paragraph{An interaction visible at one port.}
Some product of two differences must change a marginal to first
order. Exchanging the port names and the two settings if necessary,
require
\begin{equation}\label{feed}
     (\id\otimes u)L(x\otimes y)\ne0
                 \qquad\text{for some }x,y\in W .
\end{equation}
Each difference is a scalar multiple of a difference of states
by generation of the cone and normalization. A sum of independent
local generators gives zero. The choice $y=\eta-\omega$ is allowed,
but can be insufficient for detecting an interaction
(Proposition~\ref{qutrit}).

\paragraph{Preparation spanning.}
For an unbounded set of integers $n$, the states on $A^n$ obtained by
finite circuits of independent one-wire preparations, contacts,
permutations and discards span $V_n$ linearly. Extra independently
prepared wires and classical mixtures are allowed. Approximation of
every state by such circuits would suffice. This is a restriction on
the sources, including possible degrees of freedom outside the span of
independent inputs.

\subsection{Main result}
By full complex quantum theory on the given types we mean compatible
representations by complex density matrices with the usual tensor
products, trace pairing and exactly the finite quantum instruments.
These are families of completely positive maps with trace-preserving
sum. The list of types need not contain every Hilbert dimension.

\begin{theorem}[One elementary interaction]\label{main}
For a fixed generating wire in the above framework, full complex
quantum theory is equivalent to the existence of a single contact,
two settings and a source law satisfying \eqref{current},
\eqref{returns}, \eqref{mix}, \eqref{feed} and preparation spanning.
Under the other conditions, \eqref{mix} and \eqref{contrast} are
equivalent for the same device. A finite mixture suffices.

For every such experiment $J(a)=0$ for all joint scores. The contact
and its two returned motions, with permutations, implement every
unitary conjugation on each power by finite words at nonnegative
times. In trace coordinates of local Hilbert dimension $d$ the blank
is $I/d$ and the local second moment in a Hilbert--Schmidt orthonormal
basis is a positive scalar multiple of the identity.
\end{theorem}

The equivalence concerns the existence of one suitable interaction
for each fixed generator. An arbitrary quantum interaction need not
satisfy the tests. The time and the pair of ports can be chosen at
each use. State preparations, a readable bit and the other operations
of the framework remain available. The theorem makes no claim that
the interaction supplies its own clock or its own readout.

We first derive tomography and the dynamics on differences
(Section~\ref{mechanism}). We then identify the cones and their
products (Section~\ref{geometry}) and prove exact control and the
converse (Section~\ref{control}). Sections~\ref{finite}--\ref{prediction}
give finite tests, examples and quantitative consequences.

\section{From a first derivative to dynamics on every power}\label{mechanism}

\subsection{The product span cannot leak}
In any real coordinates set
\[
 p_0=\Pr(\xi=\omega),\quad M=\E\xi\xi^{\mathsf T},\quad
 F=i(M\otimes M)i^{\mathsf T},\quad P=i(V\otimes V).
\]
The support of the draw spans $V$, so $M>0$ and $\im F=P$. The
transpose here is the coordinate transpose, acting on the dual.
We use the following calibrated inner product and its tensor powers,
\begin{equation}\label{metric}
 (v,w)=p_0 v^{\mathsf T}M^{-1}w,\qquad
 (\omega,v)=u(v),\qquad (\omega,\omega)=1 .
\end{equation}
Indeed $Mu^{\mathsf T}=p_0\omega$. A dagger denotes the metric adjoint.

\begin{lemma}[No loss and no transfer]\label{noleak}
Condition \eqref{current} is equivalent to $LP\subseteq P$ and
skew-adjointness of $L|_P$ in the product metric. It implies
$T_tFT_t^{\mathsf T}=F$ for all $t\ge0$.
\end{lemma}
\begin{proof}
The derivative is $a\mathcal D a^{\mathsf T}$ with
$\mathcal D=LF+FL^{\mathsf T}$. Thus $\mathcal D\succeq0$.
For a column $w\in\ker F$ the quadratic form vanishes. Positivity
implies $\mathcal Dw=0$, hence $FL^{\mathsf T}w=0$. Taking annihilators
gives $LP\subseteq P$. This step uses combinations of arbitrary rows
with rows vanishing on $P$.

Differentiate $T_tFT_t^{\mathsf T}$ to get
$T_t\mathcal D T_t^{\mathsf T}\succeq0$. On $P$ in product orthonormal
coordinates the initial moment is $p_0^2 I$. Every singular value
of $T_t|_P$ is therefore at least one. The powers of $T_t$ are bounded
on the whole space, since the compact normalized base is mapped into
itself and contains a basis. In particular $|\det(T_t|_P)|\le1$. All the singular values equal
one. Differentiating the resulting isometry proves skew-adjointness.
Conversely, invariance and skew-adjointness give stationarity on the
whole pair by the displayed factorization of $F$ through $i$.
\end{proof}

\begin{lemma}[From circuits to tomography]\label{tomography}
Under \eqref{current}, preparation spanning is equivalent to local
tomography on all types. Either condition makes every $i_n$ onto.
\end{lemma}
\begin{proof}
On a completely factorized input a contact changes just the chosen
pair. Lemma~\ref{noleak} writes the result as a linear combination of
products with the other wires unchanged. Thus the span of such inputs
is preserved at every step, including addition and discard of wires.
This calculation uses only factorization on independent inputs.
By spanning, $i_n$ is onto at the stated widths. Appending states
and discarding them gives surjectivity at all smaller widths.

For arbitrary types $X,Y$, append complements to embed each into a
power, with a left inverse obtained by discarding the complement.
Embed a joint state in the two powers, expand into wire products and
apply the two left inverses. It is a linear combination of products
on $XY$. Product effects now separate states by injectivity of the
canonical map and separation on each factor. Conversely, under
local tomography, independent one-wire preparations already span
each power by iteration. This direction needs no condition on $L$.
\end{proof}

From now on $V_n=V^{\otimes n}$, and all placements act by the
ordinary tensor product of linear maps, since the actions agree on a
spanning set. The contact is orthogonal and fixes
$\omega_2=\omega\otimes\omega$ by normalization. Its inverse belongs
to the closure of its positive powers by compact recurrence. For
example two sufficiently close powers give a positive power near the
identity. Hence the inverse also preserves the base. The same reasoning
will apply to the local motions. This identifies inverses in a closure. In particular, a pair
calibration alone does not settle the global spanning assumption.

\subsection{What the local calibration implies}
\begin{lemma}[A linear test for local mixing]\label{local}
Under \eqref{current} and \eqref{returns}, the returned motions are
orthogonal for \eqref{metric} and fix $\omega$. Condition
\eqref{contrast} implies \eqref{mix}. Condition \eqref{mix} is equivalent
to the absence of a nonzero traceless self-adjoint operator on $W$
commuting with both restrictions.
\end{lemma}
\begin{proof}
The embeddings in \eqref{returns} multiply the local norm by the
constants $\|\eta\|,\|\zeta\|$, respectively. Orthogonality on $P$
gives local isometries. Normalization fixes the representing vector
$\omega$. A commuting operator on $W$ commutes with every word and
with $B$ in \eqref{contrast}. It acts by a scalar on $\im B$ and by
the same scalar on every translate of this line. Thus it is scalar.
In particular there is no nontrivial commuting orthogonal projection.
For skew-adjoint generators the orthogonal complement of an invariant
subspace is invariant. Subtracting the scalar part of its orthogonal
projection gives the stated linear test. Conversely a nonscalar
self-adjoint element of the commutant has a proper nonzero invariant
eigenspace.
\end{proof}

For the rest of the forward proof assume \eqref{mix}. The commutant
of an irreducible real group can contain skew operators. The distinction
matters when we tensor two representations. We first enlarge the
local group using the contact, then prove irreducibility on the powers
without assuming that real irreducibility survives tensor products.

\begin{lemma}[Marginal motions]\label{slopes}
For $p\in V$ set
\[
 D_p x=(\id\otimes u)L(x\otimes p),\qquad
 E_p x=(u\otimes\id)L(p\otimes x).
\]
For all real times their exponentials belong to the closure of
one-wire channels and are isometries fixing $\omega$. Their closed
generated group $H$ is compact and connected. It acts irreducibly
on $W$, which has dimension at least two and no nonzero fixed vector.
\end{lemma}
\begin{proof}
For normalized $p$, supplying it and discarding it after time $s/N$
gives $I+sD_p/N+O(N^{-2})$ at fixed $s$. For $s<0$ the same maps
are in closure by recurrence on the pair. Composing $N$ times with
fresh settings proves the exponential assertion for either sign.
The other port gives $E_p$. The closure of the base automorphisms
so obtained is a compact connected group. Compactness follows by
bounding maps and inverses on a basis of normalized states, and
connectedness follows from generation by continuous paths from the
identity. The Lie algebra includes the slopes for all $p$ by linearity
and spanning.

The group contains the two actual motions, since $D_\eta=D$ and
$E_\zeta=E$. If $\dim W=1$, the action of a connected compact group
on $W$ is trivial, contradicting \eqref{feed}. Thus \eqref{mix}
precludes a fixed difference. The centroid of $\Omega_A$ is fixed
by all base automorphisms and must equal $\omega$, the unique
normalized vector fixed by the two motions. Average the metric on
$W$ over the enlarged group. Its positive comparison operator with
the initial metric commutes with the two returned flows and hence
is scalar by Lemma~\ref{local}. The initial metric is therefore
itself invariant, including the orthogonal blank line.
\end{proof}

\subsection{How one response connects all supports}
Let $\G_n$ be the closed group generated by the local $H$ actions and
the contact flows on all ordered pairs of $n$ wires. Permutations can
route a contact in either order. We include the routed flows in the
generators, so $\G_n$ itself is connected. It is a compact group of
orthogonal base automorphisms in the closure of physical channels.
It fixes $\bn=\omega^{\otimes n}$.

\begin{proposition}[Propagation of real irreducibility]\label{propagate}
The action of $\G_n$ on $W_n$ is real irreducible for every $n$.
\end{proposition}
\begin{proof}
On a pair consider the block
\[
 B_2: W\otimes W\longrightarrow W,\qquad B_2(x\otimes y)=D_yx .
\]
This is the component of $L$ into $W\otimes\R\omega$, with the
unit blank suppressed. It is nonzero by \eqref{feed}. The reverse
block is $-B_2^\dagger$.

We claim that the translates of $B_2^\dagger W$ by $H\times H$
span $W\otimes W$. Otherwise let $Q$ be the nonzero orthogonal
projection on the orthogonal complement of their span. It commutes
with $H\times H$ and $B_2Q=0$. Put $\mathcal A=\End_H(W)$.
Its self-adjoint part consists of scalars by irreducibility, so it
has a basis $I,S_1,\ldots,S_k$ with $S_j^\dagger=-S_j$. Commuting
first with the first copy of $H$ and then with the second shows
$Q\in\mathcal A\otimes\mathcal A$ by expansion in a matrix basis.
Consequently
\[
 Q=I\otimes T_0+\sum_{j=1}^k S_j\otimes T_j,\qquad T_j\in\mathcal A .
\]
Taking the partial trace on the first factor shows that $T_0$ is
self-adjoint and equals $cI$, where $c=\Tr Q/(\dim W)^2>0$.
The identity $B_2Q=0$ gives, on $W$,
\[
                  cD_y+\sum_{j=1}^k D_{T_j y}S_j=0 .
\]
Each $S_j$ commutes with every $D_z$ because all their flows lie in
$H$. Each product in the sum is therefore self-adjoint, whereas
$D_y$ is skew-adjoint. The skew part would give $D_y|_W=0$ for all
$y\in W$, a contradiction. This proves the claim.

Decompose $W_n$ orthogonally into the support spaces
\[
 U_S=\bigotimes_{i=1}^n U_i(S),\qquad
 U_i(S)=
 \begin{cases}W&i\in S,\\ \R\omega&i\notin S,\end{cases}
 \qquad \varnothing\ne S\subseteq\{1,\ldots,n\}.
\]
Averaging $H$ on one site projects there onto the blank line.
Products of these averages and their complements project onto
individual supports. All these projections preserve every invariant
subspace.

The invariant span of a single $U_{\{i\}}$ contains $U_{\{i,j\}}$
for any $j\ne i$. Apply the generator on $(i,j)$, project onto the
two-site support and use the claim. Applying it on $(j,i)$ to this
whole support and projecting onto $U_{\{j\}}$ yields a nonzero
subspace whose translates fill that singleton. More generally, from
$U_S$ choose $i\in S$ and $j\notin S$. The same reverse block acts
on site $i$ and its new neighbor, tensored with the identity on
the other active factors. It generates $U_{S\cup\{j\}}$. Thus one
singleton generates all of $W_n$.

Finally, an orthogonal projection commuting with $\G_n$ preserves
each support, since it commutes with the averages. On one singleton
it is zero or the identity by \eqref{mix}. The spanning argument
forces the same choice everywhere. This proves irreducibility.
\end{proof}

Since $\dim W_n>1$, the only normalized fixed vector is $\bn$.
It is the centroid of the compact base and in particular is interior.
No step here requires transitivity on pure states.

\section{The cone determined by the source metric}\label{geometry}

\subsection{Conditioning one extra wire}
Fix $n$ and interact the first wire of the register with one fresh
wire, the latter at the first port. Denote the placed generator by
$\widehat L$ on $V\otimes V_n$. For $p\in V$, $f\in V^*$ put
\[
 S_{f,p}x=(f\otimes\id)\widehat L(p\otimes x).
\]
The metric duals of a vector and a row are denoted by a flat and a
sharp, respectively. In the calibrated metric,
\begin{equation}\label{adjoint}
                  S_{f,p}^\dagger=-S_{p^\flat,f^\sharp}.
\end{equation}
Indeed the inner product of $y$ with $S_{f,p}x$ pairs
$f^\sharp\otimes y$ with $\widehat L(p\otimes x)$. Move the skew
generator to the first argument. This uses exactly the metric on
the register tensored with the metric on the fresh wire.

\begin{proposition}[Simultaneous primal and dual orbits]\label{sym}
The cone $C_n$ is homogeneous and self-dual in the product metric.
\end{proposition}
\begin{proof}
We use the rescaling of a conditioned generator as in
\cite[Sec.~2, Eq.~(2)]{orbit}. Here \eqref{adjoint} will also give
a dual action for the same family.
For an interior normalized $p$ and a nonzero physical effect $f$
put $a=f(p)>0$. The conditional map divided by $a$ is
\[
 a^{-1}(f\otimes\id)e^{t\widehat L}(p\otimes\cdot)
            = I+(t/a)S_{f,p}+O(t^2).
\]
It preserves the cone by inclusion for either sign of $t$, by
recurrence for negative times. At $t=as/N$ its $N$-th power tends
to $e^{s S_{f,p}}$ for any real $s$. Opposite signs supply inverse
cone maps. Only positivity of these rescaled maps is being used.
The Lie algebra of cone automorphisms thus contains all $S_{f,p}$,
by bilinearity and spanning.

Let $G$ be the closure in $\mathrm{GL}(V_n)$ of the group generated
by the exponentials of all these slices for real $f,p$, positive
scalar dilations and $\G_n$. This
is a group of cone automorphisms. It is stable under adjoints by
\eqref{adjoint}, since $\G_n$ is orthogonal. Let $\fg$ be its Lie
algebra. The space $u_n\fg$ contains $u_n$ and is invariant under
right multiplication by $\G_n$ by conjugation. It contains a row
nonzero on $W_n$. Indeed, choose $x,y$ as in \eqref{feed} and a row
$f$ detecting that response. Then
\[
 u_n S_{f,x}\big(y\otimes\omega^{\otimes(n-1)}\big)
             = f(\id\otimes u)L(x\otimes y)\ne0 .
\]
The dual of the irreducible action on $W_n$ is irreducible.
The restriction of $u_n\fg$ to $W_n$ is therefore onto $W_n^*$.
Its kernel is $\R u_n$ by the dilations, giving $u_n\fg=V_n^*$. Thus $u_nG$ is
open in the dual interior. Under the metric identification,
\begin{equation}\label{same}
                (u_nG)^\sharp=G\bn ,
\end{equation}
so the latter orbit is open in the primal interior as well.

For clarity, each orbit is relatively closed in its respective
interior. For either cone, write $b$ for the starting interior
point and let $g_jb$ tend to an interior point. Eventually
$\alpha b\le g_jb\le\beta b$ for fixed $\alpha,\beta>0$.
This bounds $g_j$ on the bounded neighborhood $[-b,b]$ of zero,
and the same inequalities bound $g_j^{-1}$ there. A subsequence
of the pairs of maps and inverses converges to a mutually inverse
pair, in the group by closedness. On the dual one applies this
argument to the pullbacks, also a closed group.
Both interiors are connected. Equality of the two full orbits in
\eqref{same} and passage to their closures prove the assertion.
\end{proof}

\subsection{Ranks and the scalar field}
We recall the precise symmetric-cone facts used below
\cite[Chapters III--V]{fk}. The Koecher--Vinberg theorem identifies
a homogeneous self-dual cone with the cone of squares of a Euclidean
Jordan algebra. Its simple components give the irreducible cone
factors, unique up to permutation. On each, the Jordan trace
$\tr_J$ assigns one to every primitive idempotent. The inner product
$\tr_J(x\circ y)$ makes the cone self-dual, with $\circ$ the Jordan
product. An interior normalization functional can be put in trace
form by an automorphism, using dual homogeneity.

\begin{lemma}[The calibrated rank]\label{rank}
On each power the algebra is simple. In trace coordinates of Jordan
rank $r_n$, with unit $e_n$, we have
\[
       \bn=e_n/r_n,\qquad (x,y)_n=r_n\tr_J(x\circ y).
\]
In particular the squared norm of every pure normalized state equals
$r_n$, and $r_{n+k}=r_n r_k$.
\end{lemma}
\begin{proof}
Connectedness of $\G_n$ prevents permutation of simple factors. If
there were two or more, averaging a normalized state in each factor
would give distinct fixed states. This contradicts uniqueness.

In trace coordinates the centroid is $e_n/r_n$. To see this, the
centroid is fixed by all Jordan automorphisms, which preserve the
trace base. On a simple algebra they act transitively on primitive
idempotents by the spectral and frame theorems. A vector fixed by
all of them has the same trace pairing with each primitive idempotent
and hence is a multiple of the unit. Normalization determines the
multiple.

Compare the product metric to the inner product $r_n\tr_J(x\circ y)$
by a positive definite self-adjoint operator $R$ in the latter
metric. Both metrics identify the cone with its dual, so $R C_n=C_n$.
They represent $u_n$ by the same vector $\bn$, so $R\bn=\bn$.
Self-adjointness gives $u_nR=u_n$. All integer powers of $R$
preserve the compact base and are bounded. Every eigenvalue is
positive and must be one. This proves the metric identity. The
spectral theorem identifies normalized extreme points with primitive
idempotents, yielding the norm formula.

For any two systems a state with a pure marginal $q$ is a product.
Indeed, conditioning on a binary test on the other side splits $q$
into two substates, each proportional to $q$. Product statistics then
factor, and local tomography identifies the state. Consequently a
product of two pure states is pure, by taking marginals in any convex
decomposition. Its squared norm is the product of the squared norms.
\end{proof}

\begin{proposition}[Complex matrix spaces]\label{complex}
There is an integer $d\ge2$ such that $V_n$ with its cone and
normalization is $\Herm_{d^n}(\C)$ with the positive cone and trace.
On a wire in Hilbert--Schmidt orthonormal coordinates,
$M=(p_0/d)I$.
\end{proposition}
\begin{proof}
Let $r=r_1$. Since the wire is nontrivial and simple, $r\ge2$.
Write its dimension as $r+k r(r-1)/2$, where $k$ is the common
dimension of an off-diagonal Peirce space. In rank two it can be
any positive integer (the spin factors). In rank three the options
are $1,2,4,8$, and for rank at least four they are $1,2,4$.
The square has rank $r^2$ by Lemma~\ref{rank}, and dimension
$(\dim V)^2$ by tomography. Its Peirce dimension is therefore
\[
     k_2=\frac{2((\dim V)^2-r^2)}{r^2(r^2-1)}
          =\frac{k(4+(r-1)k)}{2(r+1)}\ \in\{1,2,4\}.
\]
For $k=1$ this is less than one, and for $k\ge4$ it exceeds four.
The option $k=3$ occurs only at rank two and would give $7/2$.
Thus $k=2$, precisely the complex matrix case, including the
four-dimensional spin factor. Taking $d=r$ gives rank $d^n$
and dimension $d^{2n}$ at every width, which likewise force the
complex case. Equation~\eqref{metric} and Lemma~\ref{rank} give
the formula for $M$.
\end{proof}

\subsection{One choice of matrix coordinates on all wires}
A matrix cone on each register still leaves the orientation of its
individual tensor factors to be determined. We give an argument using
the metric and the commuting matrix algebras on a single register.

\begin{proposition}[Compatible products on powers]\label{orient}
In the tensor coordinates induced by any fixed cone- and
trace-preserving matrix identification of $A$, all $C_n$ are the ordinary complex positive
cones and all $u_n$ are traces.
\end{proposition}
\begin{proof}
Commuting local embeddings and consistent choices of transposition
also occur in \cite[Lemma~25]{ordinary}, \cite[Appendix~J]{nak}
and \cite[SM~S5.31--S5.34]{ono}. Here three identical wires and
permutations suffice to fix the relative choices.

Let $F_n$ send the real tensor product of the one-wire Hermitian
spaces into a trace representation of $V_n$ by physical products
and linear extension. We identify the domain linearly with the
Hermitian matrices on the ordinary tensor product. The metric
formula gives a Hilbert--Schmidt isometry. The product blank gives
$F_n(I)=I$. Products of local orthogonal rank-one bases of projectors
therefore go to an orthogonal rank-one resolution of the identity,
by purity and preservation of inner products.

For a local Hermitian $X$ let $\phi_j(X)$ be the image with $X$ at
position $j$ and identities elsewhere. Expanding in any product of
local eigenbases shows that $\phi_j$ preserves squares. Moreover
different sites commute and
\[
           F_n(X_1\otimes\cdots\otimes X_n)
                  =\prod_{j=1}^n\phi_j(X_j).
\]
Indeed the terms on the right are diagonal in the common resolution,
where their eigenvalues multiply. Let $\mathcal B_j$ be the unital
complex $*$-algebra generated by $\phi_j(\Herm_d(\C))$. These
algebras commute and generate $M_{d^n}(\C)$, since the displayed
products span the Hermitian matrices. The center of each commutes
with the whole algebra and is scalar. Thus each $\mathcal B_j$
is a full matrix algebra by the finite-dimensional structure theorem
for $*$-algebras. Multiplication from their tensor product onto the
full algebra is a unital homomorphism, injective by simplicity.
Each $\dim_\C\mathcal B_j$ equals the real dimension of its
self-adjoint part, at least $d^2$ by injectivity of $\phi_j$. Their product is $d^{2n}$, so all are $d^2$.

After identifying each factor with $M_d(\C)$, multiplication is
implemented by a unitary, as is any $*$-isomorphism of full matrix
algebras by matching matrix units. Each $\phi_j$ is now a unital
Jordan isomorphism onto the Hermitian part of its factor. It preserves
rank-one projections and their transition probabilities by preservation
of squares and trace. Indeed, the factor trace is the ambient trace
divided by $d^{n-1}$, and $F_n$ preserves the ambient trace. Wigner's
theorem \cite{barg} makes it unitary conjugation, possibly preceded
by transposition. Hence, up to a single output unitary, $F_n$ is
transposition on a subset of sites.

For $n\ge3$ suppose two sites have opposite choices. In the output
coordinates with the unitary removed, physically exchanging those
sites acts as their swap and transposition on both. Use a maximally
entangled two-level projector between one of these sites and a third,
with all remaining sites in pure states. The exchange would produce
a partial transpose on the entangled pair, with eigenvalue $-1/2$.
This violates positivity. Thus the choices are uniform, and total
transposition preserves the positive cone. For $n=2$ append a third
state and then use the three-site result. In the other direction,
discarding the third site of arbitrary positive product extensions
in those same tensor coordinates gives every positive two-site
matrix. This proves the assertion.
\end{proof}

\section{Exact control and the converse}\label{control}
\subsection{From the actual flows to the full unitary group}
We now remove the auxiliary marginal motions used in the geometry
proof. Only the two returned motions and the original contact will
be needed. The distinction between control in closure and control
by finite words is important here \cite{uniform,harrow}.

Every physical event between powers is completely positive in the
coordinates of Proposition~\ref{orient}. Indeed its extension acts by
the usual tensor product on a spanning set. Applying the extension to
a maximally entangled input with a copy gives a positive Choi matrix.
Decomposing the matrix into outer products and reshaping the vectors
gives the Kraus representation. A channel with a two-sided channel inverse,
even in closure, is a unitary conjugation. If $A_i,B_j$ are their
Kraus operators, the Choi matrix of the identity has rank one, so
every $B_jA_i$ is scalar. One such product is nonzero. The corresponding
$B_j$ is invertible, forcing all $A_i$ proportional, and normalization
finishes the argument. This applies to the contact and its returned
motions by recurrence.

\begin{lemma}[Positive times]\label{times}
Let a semigroup of finite words be dense in $\PU(h)$, $h\ge2$,
and contain $e^{tZ}$ for $t\ge0$ with $Z\ne0$ in the Lie algebra.
Then every element of the group is a finite word.
\end{lemma}
\begin{proof}
The adjoint orbit of $Z$ spans the Lie algebra by simplicity.
For $m=h^2-1$ consider
$g_1 e^{t_1 Z}\cdots g_m e^{t_m Z}$. At $t_i=1$ the derivative
with respect to $t_j$, translated back on the right, is
$\Ad_{g_1 e^Z\cdots g_{j-1}e^Z g_j} Z$. Choose the fixed words
$g_j$ in order. Each new prefix ranges over a dense set when the
previous choices are held fixed. Thus the next column can be chosen
outside the span of those already obtained. The inverse function
theorem gives a nonempty open subset $O$ of the semigroup using
strictly positive times. For any target $g$, density gives a word
in $gO^{-1}$. Multiplication by an element of $O$ gives $g$.
\end{proof}

\begin{proposition}[Control by the specified device]\label{exact}
Finite words in the two returned flows give all one-wire unitary
conjugations. Adding routed contacts gives all unitary conjugations
at every width.
\end{proposition}
\begin{proof}
On one wire take the closure of the returned words. It is a compact
subgroup of $\PU(d)$. Its Lie algebra is nonzero by \eqref{mix}
and $\dim W>1$. Under multiplication by $\ii$, identify this
algebra with a real subspace of traceless Hermitian matrices. It
is invariant under both returned flows, so \eqref{mix} makes it
the whole traceless space. The ambient group is connected, hence
the closure is all of $\PU(d)$. Lemma~\ref{times} applies to one
of the nontrivial returned motions.

Now the closed group generated on $n$ wires by the actual motions
and routed contacts already contains all local $H$ actions of
Lemma~\ref{slopes}, since those are unitary by recurrence and
complete positivity. Thus its action is irreducible on $W_n$ by
Proposition~\ref{propagate}. The same Lie algebra argument, with
a local motion as the nonzero flow, gives density and exactness
at width $n$.
\end{proof}

\paragraph{Recovering a single contrast.}
In a fixed basis average over all diagonal sign changes. Then
average over all permutations fixing the first basis vector. On
the traceless Hermitians this finite mixture has image the line
through $|1\rangle\langle1|-I/d$. Its translates span all traceless
Hermitians by the spectral theorem. Proposition~\ref{exact} makes
every term an actual returned word. This proves \eqref{contrast}
from \eqref{mix} under the remaining assumptions. The converse was
proved in Lemma~\ref{local}.

\subsection{Factors, probabilities and readout}
\begin{lemma}[Extension to the given types]\label{factors}
The coordinates on powers extend compatibly to all types. All
finite quantum instruments are actual with their specified weights.
\end{lemma}
\begin{proof}
\emph{Encoding a factor.}
For a type $X$, append a fixed pure state on a complement and use
a reversible identification with a power. Denote this encoding by
$j_X$ and its left inverse, undoing the identification and discarding
the complement, by $r_X$. The encoded base is the entire face with
that pure marginal by the conditioning argument in Lemma~\ref{rank}.
Every face of a complex matrix base consists of the states supported
on one subspace. Indeed a relative interior state has support
containing the others by extension of line segments. It dominates
a positive multiple of each density matrix on its support, which
therefore belongs to the face. Use this subspace for $\HH_X$.

\emph{Consistency.}
The image of $j_X\otimes j_Y$ spans the Hermitians on the tensor
product of the two supports by tomography. The channel
$(j_Xr_X)\otimes(j_Yr_Y)$ fixes that space pointwise, so every
density matrix on the tensor support is in the image. To compare
this choice with $j_{XY}$, decode one representation and encode the
other. Both directions are restrictions of channels between powers
and are mutually inverse on the Hermitian spaces of their supports.
Thus the support dimensions agree. Restriction to an input support
and compression to an output support are completely positive, so
the inverse-channel argument gives a unitary change of basis. All iterated identifications agree on products
after the specified permutations and regroupings, hence everywhere
as conjugations, independently of scalar phases.
Encoding the output and decoding the input likewise proves complete
positivity of every physical branch. In particular, with $J_X$ the
Hilbert isometry onto the chosen support, decoding on the whole power
has coordinate map $R\mapsto J_X^*(j_Xr_X)(R)J_X$, a channel.

\emph{A single implementation of all branches.}
It suffices to implement an arbitrary instrument between powers.
For smaller supports first extend the desired instrument to the
ambient powers by composing with input decoding and output encoding,
then surround that implementation by the actual input encoding
and output decoding.

Encode the assumed perfectly distinguishable pair on a power and
pull back its test by decoding. The accepting effect has eigenvalues
zero and one. Use pure eigenvectors and their products to make as
many orthogonal readable flags $f_{ia}$ as needed. For their joint
test, the effect $F_b$ of label $b$ satisfies $F_b f_c=\delta_{bc}f_c$,
as $0\le F_b\le I$ and the codewords are perfectly distinguished.
For Kraus matrices $K_{ia}$ with outcome $i$ and index $a$, extend
the isometry
\[
 |\psi\rangle_X|0\rangle_Y|0\rangle_F
       \longmapsto
 \sum_{i,a}|0\rangle_X\otimes(K_{ia}|\psi\rangle)_Y\otimes|f_{ia}\rangle_F
\]
to a unitary on the whole register. Here $(K_{ia}|\psi\rangle)_Y$
denotes the output vector in $Y$ and the isometry condition is
$\sum_{i,a}K_{ia}^*K_{ia}=I_X$. Apply Proposition~\ref{exact}.
Reading the flags removes all cross terms between different labels,
including those later grouped together. Forgetting $a$ and discarding
unused wires realizes precisely $\sum_a K_{ia}\rho K_{ia}^*$ on
branch $i$, also with references. Unused flag outcomes have zero
probability on the image and may be assigned to any branch. This realizes the entire instrument in
one finite procedure.
\end{proof}

The state coordinates also give actual purification on a copy, since
the projector on $\sum_i\sqrt{\lambda_i}|i\rangle|i\rangle$ has the
prescribed first marginal in its eigenbasis.

\subsection{An interaction in every matrix size}
\begin{proof}[Completion of the proof of Theorem~\ref{main}]
The preceding results prove the forward implication from the
experiment, including the assertion about $M$. For the converse
fix a wire of Hilbert dimension $d\ge2$ in full complex quantum theory.
Put $P_0=\operatorname{diag}(d^2j+j^2)_{j=0}^{d-1}$ minus its scalar
part, and let $Q_0$ be the all-ones matrix minus the identity. Take
conjugation by
\begin{equation}\label{ham}
                       U_t=e^{-\ii t P_0\otimes Q_0}.
\end{equation}
Choose eigenstates $\zeta,\eta$ of $P_0,Q_0$ at nonzero eigenvalues
$\alpha,\beta$, respectively. Then
$D=-\ii\beta[P_0,\cdot]$ and $E=-\ii\alpha[Q_0,\cdot]$
give \eqref{returns}. For $\omega=I/d$ the response in
\eqref{feed} at $y=\eta-\omega$ equals $Dx$ since $\Tr Q_0=0$.

The positive differences of diagonal entries of $P_0$ are distinct.
For step $k$ they lie in $[kd^2,(k+1)d^2)$ and increase strictly
with the starting index. Thus all ordered nonzero gaps are distinct.
As in the root-space method for quantum control \cite{altafini},
in the complexified Lie algebra interpolate polynomials in
$[P_0,\cdot]$ at these gaps and at zero. Applied to $Q_0$ they
isolate every off-diagonal matrix unit, since its coefficients there
are one. Brackets give the traceless diagonals. The complexification
is $\mathfrak{sl}_d(\C)$, so the original skew-Hermitian Lie algebra
is $\mathfrak{su}(d)$. Its adjoint representation is irreducible by
simplicity, proving \eqref{mix}.

Choose a Hilbert--Schmidt orthonormal basis $F_j$ of traceless
Hermitians and a common $\epsilon>0$ small enough that
$\omega\pm\epsilon F_j$ are states. Draw the blank with probability
$p_0$, otherwise a uniform half difference $\epsilon F_j$, choosing
\[
                \frac{p_0}{d}=\frac{(1-p_0)\epsilon^2}{d^2-1}.
\]
Then $M=(p_0/d)I$, so unitary conjugation gives \eqref{current}
with equality. Independent inputs alone span every power in
ordinary quantum coordinates. This proves the converse.
\end{proof}

\subsection{An interaction missed by both returned settings}

The difference $y$ in \eqref{feed} can be essential. For the product
Hamiltonian \eqref{ham} one can use $y=\eta-\omega$. The next example
shows why restricting the test to that choice can reject a qualifying
device even if both port orders are tried.

\begin{proposition}[Distinct response tests on a qutrit]\label{qutrit}
There is a contact satisfying Theorem~\ref{main} for which the only
two returned settings obey $D_\eta=D_\omega$ and $E_\zeta=E_\omega$.
\end{proposition}
\begin{proof}
Use complex qutrits with indices $0,1,2$. Set
\[
 A_0=\operatorname{diag}(0,1,3),\quad
 O=\tfrac23\mathbf1\mathbf1^{\mathsf T}-I,\quad
 R=|1\rangle\langle2|+|2\rangle\langle1|,\quad
 B_0=OA_0O^{\mathsf T},\quad S=ORO^{\mathsf T}.
\]
Here $O$ is orthogonal. Use the Hamiltonian
$A_0\otimes I+I\otimes B_0+R\otimes S$, with
$\zeta=|0\rangle\langle0|$ and $\eta=O\zeta O^{\mathsf T}$.
Since $R\zeta=S\eta=0$, the returned motions are generated by
$A_0,B_0$. The positive gaps of $A_0$ are $1,2,3$ and every
off-diagonal entry of $B_0$ is nonzero. The interpolation argument
above gives \eqref{mix}. Use the same isotropic draw construction
with $\omega=I/3$. For any $p$,
\[
 D_p x=-\ii[(\Tr p)A_0+\Tr(Sp)R,x].
\]
Thus $D_\eta=D_\omega$, and likewise $E_\zeta=E_\omega$.
But $D_S x=-2\ii[R,x]$ is nonzero for some traceless $x$.

For uniqueness, a full return at any right setting $p$ implies
$D_p I=0$ by this formula. Applying \eqref{returns} to $I$ gives
$I\otimes[B_0,p]+R\otimes[S,p]=0$. Both commutators vanish.
Applying it to a matrix with $[R,x]\ne0$ then gives
$Sp=\Tr(Sp)p$. In the eigenbasis of the simple matrix $B_0$, $p$
is diagonal, while $S$ exchanges the last two basis vectors and
annihilates the first. Only $p=\eta$ is possible. Interchanging
the roles proves uniqueness of $\zeta$. The two motions fix only
one trace-one matrix by irreducibility, so changing the calibrated
blank cannot rescue the restricted test.
\end{proof}

\begin{corollary}[One product source]\label{seed}
Preparation spanning in Theorem~\ref{main} can be replaced by the
following condition. For some normalized $p\ne\omega$ and unbounded
widths the orbit of $p^{\otimes n}$ under contacts, returned motions
and permutations spans $V_n$. In the resulting theory this holds at
every width for every such $p$.
\end{corollary}
\begin{proof}
Fresh auxiliary settings make the alternative sufficient for the
original spanning condition. Conversely $p^{\otimes n}$ is not
maximally mixed, by a marginal. Differences between its unitary
images have nonzero invariant span, necessarily all of $W_n$ by
Proposition~\ref{propagate} and Proposition~\ref{exact}. One orbit
point restores normalization.
\end{proof}

\paragraph{Why the readable bit is specified.}
Keep all quantum states and all unitary conjugations but use only
binary destructive tests with $0<F<I$ on any register as primitive
readouts, together with the structural operations and finite circuits.
These tests separate states, and all contact conditions still hold.
Along every possible finite history, each genuine test outcome has
positive conditional probability on every normalized input. Classical
coins with zero weight can simply be deleted. Induction shows that
the support of the final classical record is independent of the
input. No finite grouping of records can then perfectly distinguish
two states. This example isolates the use of the framework's bit
assumption in passing from gates to instruments.

\section{Testing the fluctuation condition}\label{finite}

\subsection{A finite list of one-sided inequalities}
Polarization always gives a finite test for \eqref{current} if one
reconstructs a symmetric matrix and checks its eigenvalues. Can we
instead require just nonnegative derivatives on a prescribed list
of scores? The following construction works even for an irreversible
semigroup. It uses the geometry of the pair for calibration, with
no knowledge of its generator.

Write $q=\dim P=(\dim V)^2$ and $h=\dim V_2-q$. Choose coordinates
whose first $q$ vectors span $P$ and in which
\[
 F=\begin{pmatrix}I_q&0\\0&0\end{pmatrix},\qquad
 L=\begin{pmatrix}A_*& *\\ C_*& *\end{pmatrix}.
\]
Take the complementary coordinate vectors in $\ker u_2$, possible by
subtracting multiples of $\omega\otimes\omega$. Change basis within
$P$ to achieve the displayed form of $F$. Use the
base norm on $V_2$, given by the infimum of $u_2(y)+u_2(z)$ over
$y,z\in C_2$ with $x=y-z$. It is contractive under channels, by
applying the channel to a decomposition. On $P$ use its restriction.
For a score written $(x^{\mathsf T},z^{\mathsf T})$ put
\begin{equation}\label{half}
 j(x,z)=\tfrac12 J((x^{\mathsf T},z^{\mathsf T}))
        =x^{\mathsf T}A_*x+z^{\mathsf T}C_*x .
\end{equation}

\begin{proposition}[A finite sign test]\label{frame}
One can choose $q(q+1)/2+qh-1$ scores, independently of $L$, such
that nonnegative derivatives on this list imply \eqref{current}.
The list uses joint calibration when $h>0$.
\end{proposition}
\begin{proof}
Identify the Euclidean coordinate space $\R^q$ with the hyperplane
$\mathbf1^\perp$ in $\R^{q+1}$. Form the $s=q(q+1)/2$ vectors
\[
           x_{ab}=(e_a-e_b)/\sqrt{q+1},\qquad a<b .
\]
Their outer products sum to the identity on this hyperplane and
form a basis of its symmetric matrices. Indeed each kills $\mathbf1$
on the full space, and the off-diagonal entries isolate the individual
coefficients of a linear combination. Choose the isometry of the
hyperplane so that $x_0=x_{12}$ is parallel to the transpose of
$u_2|_P$. Then $(x_0^{\mathsf T},0)$ is proportional to $u_2$ and
$j(x_0,0)=0$ by normalization. Omit this test. Select the independent
members $x_i=x_{i,q+1}$, $1\le i\le q$, none equal to $x_0$ since
$q\ge4$. Let $\ell_i$ be their dual coordinate
functionals on $P$, and $k_j$ the $h$ complementary coordinate
vectors in $V_2$. With dual norms taken on the restricted base-norm
space, put
\[
 K=\Big(\sum_i\|\ell_i\|_*\Big)\Big(\sum_j\|k_j\|\Big),
 \qquad R>qhK .
\]
Any upper bound on $K$ suffices. For instance signed decompositions
of the $k_j$ into states and of extensions of $\ell_i$ into effects
give upper bounds using the sums of absolute coefficients.

For each remaining unselected vector $x$ test $j(x,0)$. For each $x_i$ use
the $h+1$ tests
\[
              j(x_i,R e_j)\quad(1\le j\le h),\qquad
              j(x_i,-R\mathbf1_h).
\]
When $h=0$ simply test $j(x,0)$ for all $x\ne x_0$. Averaging the tests for
a fixed $x_i$ gives $a_i=x_i^{\mathsf T}A_*x_i\ge0$. Thus
$a_x=x^{\mathsf T}A_*x\ge0$ for every frame vector and
$\sum_x a_x=\Tr A_*$. Each coordinate of $C_*x_i$ is at least
$-a_i/R$ and the sum of the coordinates is at most $a_i/R$.
For $h>0$ this gives $\max_j|(C_*x_i)_j|\le h a_i/R$. Expanding
on the chosen basis in the domain and the complement in the range
yields
\[
             \|C_*\|_{P\to V_2}\le(hK/R)\Tr A_* .
\]

To close the estimate, contractivity and the first-order expansion
of $e^{tL}$ on $P$ give
$\|I+tA_*\|_{P\to P}\le1+t\|C_*\|_{P\to V_2}+O(t^2)$.
The determinant in modulus is at most the $q$-th power of this norm,
by applying the map to the unit ball and comparing volumes. Hence
\[
        0\le\Tr A_*\le q\|C_*\|_{P\to V_2}
                  \le(qhK/R)\Tr A_* .
\]
It follows that $C_*=0$ and all $a_x=0$. The frame property gives
$A_*+A_*^{\mathsf T}=0$. Equation~\eqref{half} now vanishes for
every score.
\end{proof}

\paragraph{Errors on a calibrated pair.}
If every listed $j$ is at least $-\epsilon$ in these coordinates,
take $b_{x_0}=0$ and $b_x=a_x+\epsilon$ for $x\ne x_0$.
The same calculation gives
\[
  0\le\sum_x b_x
       \le\frac{(s-1)\epsilon}{1-qhK/R},\qquad
  \|C_*\|_{P\to V_2}
       \le\frac{hK}{R}\frac{(s-1)\epsilon}{1-qhK/R}.
\]
Indeed the upper bound $\Tr A_*\le q\|C_*\|$ is unchanged. These
bounds concern errors on the derivatives, including any extrapolation
and rescaling of scores. The list presumes a full pair basis and places no bound on
uncalibrated directions. Spanning across widths is a separate
assumption. No optimality of the
number of inequalities is asserted.

\Needspace{17\baselineskip}
\subsection{A test at two positive delays}\label{delays}

All four conditions on the pair can be tested without derivatives.
Let $\mathcal T$ be a finite nonempty set of positive delays. Fix the
same source, $\eta$ and $\zeta$ at all delays. Use the following tests
relative to the calibration at time zero. Put $U=i(W\otimes W)$.
\begin{enumerate}
\item For each $s\in\mathcal T$ require
$F_s:=T_sFT_s^{\mathsf T}\succeq F$.
\item For each $s$ require full returns
\[
 T_s(v\otimes\eta)=R_s v\otimes\eta,\qquad
 T_s(\zeta\otimes v)=\zeta\otimes S_s v
 \qquad(v\in V).
\]
\item The family of all $R_s|_W,S_s|_W$ together has no common
nonzero proper real invariant subspace.
\item At some $s$, some $T_s(x\otimes y)$ with $x,y\in W$ has a nonzero
marginal on at least one port.
\end{enumerate}
Only the restrictions of $T_s$ to independent inputs are needed.
For example, one can recover each $F_s$ by polarization using joint
scores, and determine the returned maps by the corresponding marginals.

\begin{theorem}[Exact timing criterion]\label{sampling}
If $\mathcal T$ contains two delays of irrational ratio, the four
tests are equivalent to \eqref{current}, \eqref{returns}, \eqref{mix}
and \eqref{feed} for the same experiment. The first test then holds
with equality. If all ratios are rational, the tests can hold together
with preparation spanning even when local tomography fails.
\end{theorem}
\begin{proof}
At each sampled time the first inequality implies $P\subseteq T_sP$
by inclusion of ranges, hence equality by dimension. On $P$ whiten
the initial moment. The singular values of $T_s|_P$ are at least one
and its powers are bounded, so $F_s=F$ as in Lemma~\ref{noleak}.

For this proof extend $T_t=e^{tL}$ as a matrix group to real $t$.
The times preserving $F$ under congruence form a closed subgroup of
$\R$. For any fixed subspace, its invariance times also form a closed
subgroup, since an invertible matrix preserving a subspace maps it
onto itself. A pair of times of irrational ratio generates a dense
additive subgroup. Thus preservation of $F$ and invariance of the
two returned subspaces hold at every time. Differentiation gives
\eqref{current} and \eqref{returns}. Conversely, these two equations
imply the first two sampled tests by Lemma~\ref{noleak} and exponentiation.

In particular $R_s=e^{sD}$ and $S_s=e^{sE}$. Apply the subspace
argument separately to these two flows on $W$. Common invariant
subspaces of the sampled family are precisely those common to $D,E$.
Under the first test $P$ is invariant at all times.
Within $P$ the simultaneous kernel of both marginals is $U$, as seen
by expanding $V=\R\omega\oplus W$. Hence failure of the last test
means invariance of $U$ at every sampled time, equivalently $LU\subseteq U$.
This is exactly failure of \eqref{feed} at both ports. Section~\ref{alias}
proves the assertion for rational ratios.
\end{proof}

The use of incommensurate times to distinguish continuous flows
is familiar in system identification \cite{ding,yue,parvaiz}. Here
only particular subspaces and a possibly singular second moment
need to be preserved. No logarithm of a measured channel is needed.
The theorem concerns exact pair data. The continuous semigroup, the
ability to choose arbitrary positive durations in circuits, and the
separate spanning condition in Theorem~\ref{main} are retained. A
finite alphabet of gates has only countably many finite words and
does not itself implement the continuum of unitary conjugations.

\subsection{A sufficient law for the generator}
\begin{proposition}[Two reciprocal terms]\label{two}
In the metric \eqref{metric}, let $D,E$ be skew-adjoint with
$D\omega=E\omega=0$, $D\ne0$, and let $J_1,J_2$ be self-adjoint.
Assume \eqref{mix}, preparation spanning and the following identities
on the full pair,
\begin{align}
 L(v\otimes w)&=Dv\otimes J_2w+J_1v\otimes Ew,\label{split}\\
 D\zeta&=E\eta=0,\qquad J_1\zeta=\zeta,\qquad
 J_2\eta=\eta,\qquad uJ_2\omega=0 .\notag
\end{align}
Then the contact satisfies Theorem~\ref{main}. Such a law exists
in every complex matrix size $d\ge2$.
\end{proposition}
\begin{proof}
Each summand preserves the product span and is skew there, so
Lemma~\ref{noleak} gives \eqref{current}. The setting equations give
\eqref{returns}. The response in \eqref{feed} at $y=\eta-\omega$ is $Dx$ since $uE=0$
and $uJ_2(\eta-\omega)=1$, and is nonzero for a suitable $x\in W$.
In the example \eqref{ham} take
\[
         J_1v=\frac{P_0v+vP_0}{2\alpha},\qquad
         J_2w=\frac{Q_0w+wQ_0}{2\beta}.
\]
They are self-adjoint in the scalar Hilbert--Schmidt metric.
Expanding the right side of \eqref{split} gives
$-\ii[P_0\otimes Q_0,v\otimes w]$, and the settings satisfy the
remaining equations.
\end{proof}
The $J_i$ are linear response coefficients. They need not be physical
channels. Measuring only marginal responses cannot establish
\eqref{split}, since a further joint term could have zero marginals.

\section{What the two hypotheses exclude}\label{examples}

\subsection{The loss seen by a joint score}
Throughout this section use
\[
 X=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad
 Y=\ii XZ .
\]
For a first illustration consider real two-level quantum theory
\cite{hardy}. With $J_0=XZ$ take orthogonal conjugation by
$\exp(tJ_0\otimes Z)$, a real collision of the type considered in
\cite{collision}. Draw $I/2,X/2,Z/2$ uniformly. The latter two
are half differences of eigenstates. In Hilbert--Schmidt coordinates
$M=I_3/6$. On the real symmetric pair the product span has orthogonal
complement $\R(J_0\otimes J_0)$, and $F$ is $1/36$ times the
orthogonal projection onto $P$. The skew generator satisfies
\[
   L(I\otimes X)=-2 J_0\otimes J_0,\qquad
   L(J_0\otimes J_0)=2 I\otimes X .
\]
Every score in the span of product outcomes has zero derivative in
\eqref{current}. Yet the joint score represented by
$I\otimes X+J_0\otimes J_0$ has $J(a)=-4/9$, by pairing this
matrix with $2L(I\otimes X)/36$. This calculation isolates the
cross term. The following models retain both returned motions.

\subsection{Two choices of coupling on the same state spaces}
\begin{proposition}[Independent roles of readout and preparation]\label{edge}
There are theories satisfying \eqref{returns}, \eqref{mix},
\eqref{contrast} and \eqref{feed}, with reversible continuous
placements at every width and a non-tomographic pair, exhibiting
each of the following behaviors.
\begin{enumerate}
\item Every joint score satisfies \eqref{current}, but preparation
spanning fails at every width greater than one.
\item Preparation spanning holds at every width. Every linear
combination of product scores has zero derivative in
\eqref{current}, but one joint score has strictly negative derivative.
\end{enumerate}
\end{proposition}
\begin{proof}
\emph{Composition and operations.}
Use the latent composition of Erba and Perinotti
\cite[Sec.~II, Eqs.~(2)--(4)]{latent} for states and independent products. Each
vertex carries a qubit, and each unordered pair carries another
qubit called its edge. The state space at width $n$ is the entire
density-matrix space on $n+\binom n2$ qubits. Joining two independent
blocks inserts $P_+=(I+Z)/2$ on each new edge across the cut.
Thus $i(R)=R\otimes P_+$ on two vertices. Product readout traces
the edge. In particular $\dim V_2=64$ whereas $\dim P=16$.
This dimension count is inherent in the composition rule.

Allow arbitrary state preparations and destructive quantum tests on
each block. Tests separate all states. On a subblock a destructive
test acts on its vertices and internal edges and traces the removed
systems and all incident crossing edges. Discard is the single-outcome
case. Permutations relabel the factors. In addition to these
operations and their finite circuit combinations, take contact on
an ordered pair by the Hamiltonian below, acting only on the two
vertices and their common edge. Preparation spanning is tested with
the restricted source circuits of Section~\ref{setting}.

The composition is associative because every new edge is inserted
once in the same state. Disjoint operations commute also on entangled
inputs. An edge between the blocks is untouched if both endpoints
survive, traced if an endpoint is deleted and initialized afresh
for a newly created endpoint. No operation internal to one block
tests a crossing edge. These rules give interchange and factorization
on independent inputs. For fixed input and output widths, each
circuit history specifies a partial injection of the surviving input
vertices into the outputs. This fixes its action on edges crossing
to spectators. Grouping the internal linear maps by these finitely
many injections determines the action on all extensions. In detail,
for injection $s$ the extension of an internal branch $\Phi_s$ is,
after regrouping, $\Phi_s\otimes\id_{\rm spectator}\otimes\chi_s$.
On crossing edges $\chi_s$ transports the surviving factors, traces
the deleted ones and inserts the new ones. Hence
$\chi_t\chi_s=\chi_{t\circ s}$ for successive partial injections.
For disjoint branches the same rule on a shared edge gives the
same map in either order, including deletion followed by creation
at opposite endpoints. Sum the extensions over histories. Thus
classical grouping and insertion into larger circuits are consistent.

\emph{The contact.}
Use vertex order followed by the edge, and put
\begin{equation}\label{edgeham}
 Q=\frac{I-Z}{2}\otimes\frac{I-X}{2},\qquad
 H_\lambda=Z\otimes X\otimes I+I\otimes I\otimes Z
                              +\lambda Q\otimes X,\quad \lambda=0,1 .
\end{equation}
Take conjugation by $\exp(-\ii tH_\lambda)$, with
$\eta=(I+X)/2$ and $\zeta=(I+Z)/2$. The projector $Q$ annihilates
each returned subspace and the edge $Z$ preserves the initial ray.
Thus the full returns hold with generators
$-\ii[Z,\cdot]$ and $-\ii[X,\cdot]$. They produce all vertex
rotations by the usual Euler decomposition about two orthogonal axes. Supplying a fresh vertex, acting and discarding it does
so even on correlated old inputs, since the new edge starts in
$P_+$ and all old edges are untouched. Averaging the identity with
conjugation by $Z$ retains exactly the $Z$ contrast, whose rotations
span. For $\omega=I/2$ the response in \eqref{feed} at $x=X$, $y=\eta-\omega$ is $2Y$.

Draw $I/2,X/2,Y/2,Z/2$ uniformly, so $M=I_4/8$ in Hilbert--Schmidt
coordinates. For either coupling the visible slope on a vertex
matrix $R$ is $-\ii[Z\otimes X,R]$, since $\Tr(XP_+)=0$.
This skew map gives zero drift for every visible row. At $\lambda=0$
the product span itself is invariant and the same holds for all
scores. Every restricted preparation leaves every surviving edge in
$P_+$, even with additional wires and discards. This proves the first
case.

For $\lambda=1$ consider the joint score represented by
$Q\otimes(I+Y)$, which is twice a physical effect. More generally
\[
 a\,i(R)=\Tr(QR),\qquad a L i(R)=-2\lambda\Tr(QR).
\]
Indeed $Q$ commutes with $Z\otimes X$, $Q^2=Q$ and
$-\ii[X,P_+]=-Y$. Since $Q$ is rank one, the mean squared initial
signal is $\Tr(Q^2)/64=1/64$. Hence
\begin{equation}\label{edgedrift}
                         J(a)=-\lambda/16 .
\end{equation}

\emph{Spanning at $\lambda=1$.}
Consider the compact closure of the available unitary words on a
fixed register and use Hermitian generators, with Lie bracket given
by $\ii$ times the matrix commutator. Conjugate $H_1$ by the local
Pauli rotations and average independently on both vertices. This puts
$I\otimes I\otimes(Z+X/4)$ in the Lie algebra. Averaging on just one
vertex at a time and subtracting the previous average gives nonzero
multiples of
\[
                   Z\otimes I\otimes X,\qquad I\otimes X\otimes X .
\]
Commuting the first with the edge generator gives
$Z\otimes I\otimes Y$ up to scale, and commuting again with the
first gives the edge $Z$. The edge $X$ follows from the average.
We have all single-qubit rotations and couplings along the connected
graph joining each edge qubit to its two endpoint qubits.

For completeness, start with a controlled block and adjoin one
neighbor. Conjugates of a nonzero traceless product coupling by
independent special unitaries span the tensor of both traceless
spaces. Each factor's adjoint orbit spans by simplicity, and the
choices are independent. With the two local Lie algebras these
products span all traceless Hermitians of the larger block. Induction
along a spanning tree gives the full unitary conjugation group in
closure. Starting with pure product vertices and the pure fresh edges
thus gives every pure state in closure. A linear subspace in finite
dimension is closed, so the actual finite preparations span. This
proves the second case.

The placements also have actual inverses. At $\lambda=0$ the two
commuting Pauli terms give period $\pi$ for conjugation. At
$\lambda=1$ the preceding generation on two vertices and their edge
gives density in $\PU(8)$, and Lemma~\ref{times} gives exact inverses
on that triple. The words realize vertex rotations using fresh
auxiliaries, so they leave all old crossing edges untouched. This
implements the inverse on every extension.
\end{proof}

\subsection{What periodic sampling misses}\label{alias}

\begin{proof}[Rational-ratio case of Theorem~\ref{sampling}]
Write each delay as $m\tau$ for an integer $m\ge1$ and a common
$\tau>0$. This is possible by clearing denominators of the finitely
many ratios. Use \eqref{edgeham} at $\lambda=1$, scaled by
$c=\pi/(\sqrt2\,\tau)$. Continuous-time preparations are unchanged
by this rescaling. Write $a=cm\tau=m\pi/\sqrt2$. On the two vertex
sectors $I-Q$ and $Q$ the edge evolves under $Z$ and $Z+X$,
respectively. On the initial edge vector $|0\rangle$ the two
unitaries act by the phases $e^{-\ii a}$ and $(-1)^m$, since
$(Z+X)^2=2I$. Thus the edge returns exactly and the vertex unitary is
\begin{equation}\label{aliasgate}
 V_m=e^{-\ii a} e^{-\ii a Z\otimes X}
                           e^{\ii(m\pi+a)Q}.
\end{equation}
The visible moment is scalar on $P$, so $F_{m\tau}=F$. The returned
rotations about $Z$ and $X$ both have angle $2a$. Each generates a
dense circle as $a/\pi$ is irrational, and the two circles act jointly
irreducibly on traceless qubit matrices.

Expanding $Q$ shows that up to a phase and local unitaries on the
output, $V_m=e^{\ii\theta_m Z\otimes X}$ with
$\theta_m=m\pi(1-3/\sqrt2)/4$. This last unitary takes $X\otimes X$ to
\[
 \cos(2\theta_m)X\otimes X-\sin(2\theta_m)Y\otimes I .
\]
The sine is nonzero, so the fourth test holds as well. Nevertheless
the pair has dimension $64$ and $J(a_{\rm joint})=-c/16$ for the
score in \eqref{edgedrift}. The edge moves between sampled times.
\end{proof}

\paragraph{Exactness and finite precision.}
Even for irrational ratios there is no uniform estimate of the
initial drift from small sampled moment errors without further
restrictions. In the same model take
\[
 H^{(k)}= Z\otimes X\otimes I+
          k\big(I\otimes I\otimes Z+Q\otimes X\big),\quad k=1,2,\ldots
\]
The two terms commute. The tuple of unitaries generated by the
parenthesis at the finitely many delays belongs to a compact group.
Along unbounded positive integer powers it returns arbitrarily close
to the identity (take differences of indices in a convergent
subsequence). Along these $k$ the sampled moments converge to $F$
and the returns are exact, whereas $J(a_{\rm joint})=-k/16$.
The Lie algebra calculation in Proposition~\ref{edge} is unchanged
because the extracted edge terms are multiplied by a nonzero factor.
For an irrational pair some $s/\pi$ is irrational, giving dense
returned rotations about two axes for all $k$. The limiting vertex
response at that delay is nonzero since $\sin(2s)\ne0$, and persists
by continuity. This example separates exact
identification from a uniform bound on errors.

\subsection{Comparison with a product determinant}\label{curvature}
Let $\pi:V_2\to V\otimes V$ be given by product outcomes. To see it
is well defined, condition on a local outcome on one side. The
result on the other side is a substate, so linear relations between
rows there are respected. Apply the same reasoning on the opposite
side. Thus product rows give a bilinear pairing on the two local
duals and $\pi i=I$. Put $K_0=\ker\pi$. In $P\oplus K_0$ write
$L=\bigl(\begin{smallmatrix}A_0&B_0\\C_0&D_0\end{smallmatrix}\bigr)$.
For a square table $N_t$ using bases of product inputs and output rows,
the determinant ratio cancels the two bases, as in the probability-table
method of \cite[Eq.~(13)]{ratio}. Near zero,
\[
 \ell(t)=\log|\det N_t/\det N_0|=\log|\det(\pi T_t i)|,\qquad
 \ell''(0)=\Tr(B_0C_0).
\]
Indeed the first two derivatives of $\pi T_t i$ are $A_0$ and
$A_0^2+B_0C_0$, giving the formula by the logarithm series.

\begin{proposition}[A replacement under orthogonality]\label{replacement}
If the contact is isometric in some inner product with $P\perp K_0$,
then $\ell''(0)=-\|C_0\|_F^2$ in that metric. Under this additional
assumption, \eqref{current} is equivalent to $\ell''(0)\ge0$
together with \eqref{current} restricted to the span of product rows.
\end{proposition}
\begin{proof}
In orthonormal splitting coordinates $B_0=-C_0^\dagger$, using the
adjoint in the stipulated metric. Thus the sign test forces $C_0=0$.
Then $LF+FL^{\mathsf T}$ has only a product block, tested completely
by the visible rows. Conversely Lemma~\ref{noleak} gives $C_0=0$
and all the required inequalities.
\end{proof}

Such a metric exists, for example, if a compact group of base
automorphisms containing the contact has a subgroup preserving both
summands with no nonzero intertwiner from $P$ to $K_0$. Average an
inner product over the full group. Orthogonal projection onto $K_0$
restricted to $P$ is then an intertwiner and must vanish.

For the real example above the curvature is $-4$. For
\eqref{edgeham}, remove the commuting visible unitary.
The edge evolves conditionally under $Z$ or $Z+\lambda X$.
The diagonal blocks for $Q$ and $I-Q$ are fixed and three complex
coherences acquire the overlap of the two evolved edge vectors
or its conjugate. The squared modulus of this overlap is
$1-\lambda^2\sin^2(t\sqrt{1+\lambda^2})/(1+\lambda^2)$, by squaring
$Z+\lambda X$ before exponentiation. Hence
\[
       \det(\pi T_t i)=
       \left(1-\frac{\lambda^2}{1+\lambda^2}
                    \sin^2(t\sqrt{1+\lambda^2})\right)^3,
             \qquad \ell''(0)=-6\lambda^2 .
\]
In particular the product second moments can all be stationary to
first order even when the determinant changes to second order.
The reconstruction in Theorem~\ref{main} uses neither this curvature
nor the additional orthogonality assumption.

\paragraph{Where reconstruction criteria overlap.}
Under \eqref{current} alone, Lemma~\ref{noleak} already gives
$\ell(t)=0$ for every $t$, since $\pi$ inverts $i$ on an invariant
isometric product space. With preparation spanning, placements with
spectators are continuous and reversible in closure. The blank is
the centroid under the mixing and response conditions. If $y=\eta-\omega$ works in \eqref{feed}, the data
also satisfy the returned-setting criterion of
\cite[Theorem~2]{curvature}. Proposition~\ref{qutrit} shows that
this particular response can vanish. In the proof of that theorem
the response establishes variation of a marginal slope,
which \eqref{feed} supplies for a general $y$. The finite alphabet
of Lemma~\ref{moment} supplies the irreducible list in
\cite[Theorem~2]{clock}. Its letters are isometries, and its
scalar commutant excludes nontrivial invariant projections.
Here the one-sided joint test yields an invariant product span
and metric without assuming reversibility or spectator continuity.

\section{A quantitative consequence for prediction}\label{prediction}
The source used at time zero has a second role. It balances a
reference signal on every support at once. To quantify this we use
random words in the available motions and ask how well a specified
interchange of two signals predicts their product. This section
assumes the experiment of Theorem~\ref{main} throughout. We work
in unscaled Hilbert--Schmidt coordinates.

\subsection{A finite alphabet at every width}
Fix $n$ and write $m=d^{2n}-1=\dim W_n$. Use adjacent exchanges,
contacts on adjacent ordered pairs and the two returned motions
at each site. Sample the flows at either of two positive times
whose ratio is irrational. Assign any fixed strictly positive
probabilities to the alphabet at that width. A word $G$ is the
ordered product of independent letters restricted to $W_n$.
Brackets denote averaging over the letters and a length chosen
uniformly in $\{0,\ldots,N-1\}$, followed by $N\to\infty$.
The same word played twice acts by $G^2$.

\begin{lemma}[Replay moment]\label{moment}
For matrix entries in an orthonormal basis of $W_n$,
\begin{equation}\label{replay}
 \langle G_{ij}G_{kl}\rangle=\delta_{ik}\delta_{jl}/m,\qquad
 \langle G^2\rangle=I/m .
\end{equation}
The same formulas hold using a single common delay $\tau$ for
all flows at all widths, for every sufficiently small $\tau>0$.
\end{lemma}
\begin{proof}
The sampled semigroup has compact group closure by recurrence.
The integer span of the two times is dense in $\R$, so every flow
is in this group. By Proposition~\ref{exact} its commutant on $W_n$
is scalar. Indeed the complexified conjugation representation is
the adjoint representation on $\mathfrak{sl}_{d^n}(\C)$, irreducible
by simplicity.

For a single delay take $\tau$ small enough that each eigenfrequency
$\nu$ of each of $D,E,L$ satisfies $|\tau\nu|<\pi$ (eigenvalues are
$\ii\nu$). Placements tensor with identities, so this choice is
independent of $n$. The principal logarithm of each sampled gate
recovers the placed generator times $\tau$, also on $W_n$. Hence
any commuting operator commutes with every flow and the exchanges.
This proves the same commutant assertion without requiring density
of the single-delay words.

For letters $g$ with weights $p_g$ put $R=\sum_g p_g\,g\otimes g$.
The word second moment at length $k$ is $R^k$. This is the usual
moment-operator method for random circuits and designs
\cite{design,random}. A fixed vector of $R$ is fixed by every
$g\otimes g$ by equality in the norm bound for a convex combination
of orthogonal images. Under matrix vectorization this is the
commutant, hence the line through $\operatorname{vec}I$.
Its orthogonal complement is invariant. The Ces\`aro averages of
the powers vanish there by the geometric sum formula, since
$I-R$ is invertible there and the powers are bounded. The limit is
therefore the orthogonal projection onto $\operatorname{vec}I$,
giving the entry formula. Summing $\langle G_{ij}G_{jl}\rangle$
over $j$ gives the second assertion.
\end{proof}

For invertible letters with visibility, a positive signed replay mean determines the
dimension in \cite[Proposition~4]{clock}. Here the dimension is
already known, and the moment enters a prediction problem.
The group average of a square in \eqref{replay} is the real-type
case of the Frobenius--Schur formula \cite{word}. For related averages
of squared outcome signals and spectral form factors see
\cite[Lemma~13]{mdv} and \cite[Eq.~(5)]{liao}.

\paragraph{Finite weighted realization.}
At each fixed width a finite distribution of actual sampled words
also realizes \eqref{replay}. Let $K$ be the compact closure of
the sampled words. The Haar mean of $g\otimes g$ over $K$ is the
same invariant projection. It lies in the relative interior of the
convex hull of these matrices. Indeed any supporting functional
attaining its maximum at the mean is constant on the whole image
by continuity and full support of Haar measure. Enclose the mean
in the relative interior of a small full-dimensional simplex in
this hull, working in its affine span. Each vertex can be approximated
by a convex combination of actual word matrices. Sufficiently small
perturbations keep the mean in the simplex, proving the claim.
The zero-dimensional case is immediate. This gives a different
sampling law and makes no claim about the length of the words.

\subsection{A prediction using one detector}
Fix any nonconstant outcome on the first wire. With the other wires
discarded its row on $W_n$ is a nonzero $b$ at every width.
Let $G,H,F'$ be independent word records under the preceding averaging
rule, and $Y_0$ an independent reference in $W_n$ with finite,
positive mean squared norm. For $v\in W_n\setminus\{0\}$ define
the target $U$ and the predictor $\widehat U$ by
\begin{equation}\label{predictor}
       U=(bH Y_0)(bGv),\qquad
       \widehat U=(bG Y_0)\,\langle bH (F')^2 v\rangle_{F'} .
\end{equation}
The reference trades places with the input. The same $F'$ is
used twice without an intervening measurement. Its mean is taken
with $H$ fixed \emph{before} squaring the prediction. Independent
repetitions of this inner experiment can be used for the square.
The outer expectation includes the reference and independent
averages over $G,H$. All signals are linear combinations of outcome
probabilities. In particular any $v$ can be represented by a
scaled state difference.

\Needspace{10\baselineskip}
\begin{theorem}[Best worst-direction gain for the fixed rule]\label{gain}
Let $S=\E Y_0Y_0^{\mathsf T}$ on $W_n$. The fractional improvement
over predicting zero satisfies
\begin{equation}\label{gainform}
 \Gamma(v):=\frac{\E U^2-\E(U-\widehat U)^2}{\E U^2}
       =\frac{2}{m}\frac{v^{\mathsf T}S v}{\|v\|^2\Tr S}
          -\frac1{m^2}.
\end{equation}
The largest possible value of $\min_{v\ne0}\Gamma(v)$ is $1/m^2$.
It is attained simultaneously at all widths by the same local
source law of Theorem~\ref{main}, using independent draws and
\begin{equation}\label{ref}
 Y_0=\xi_1\otimes\cdots\otimes\xi_n
          -\Big(\prod_j u(\xi_j)\Big)\omega^{\otimes n}.
\end{equation}
\end{theorem}
\begin{proof}
Put $c=\|b\|^2/m$. Then
$\langle G^{\mathsf T}b^{\mathsf T}bG\rangle=cI$ and the inner mean
in \eqref{predictor} is $bHv/m$. Independence gives
\[
 \E U^2=c^2\Tr(S)\|v\|^2,\qquad
 \E(U\widehat U)=c^2v^{\mathsf T}Sv/m,\qquad
 \E\widehat U^2=\E U^2/m^2 .
\]
This proves \eqref{gainform}. The smallest eigenvalue of
$S/\Tr S$ is at most $1/m$, with equality exactly for $I/m$.
The uncentred second moment of the independent draws is
$M^{\otimes n}$, scalar by Proposition~\ref{complex}. Subtraction
in \eqref{ref} now projects orthogonally off the scalar direction.
\end{proof}

\subsection{The cost of using only normalized product states}
For optimal product measurements the ratio of the product and joint
frame stabilities is $(d^n+1)/(d+1)^n$, by the single-system bound
and multiplicativity in \cite[Eqs.~(26)--(27), (32)--(35)]{saini}.
The same factor occurs below. Our optimization concerns the centered
reference in \eqref{predictor} and includes correlated draws of mixed
product inputs, for which a tensor product of local frame operators
need not describe the second moment.

\begin{theorem}[Normalized references]\label{raw}
Restrict the reference to
$Y_0=\rho_1\otimes\cdots\otimes\rho_n-I/d^n$ with normalized
local density matrices and positive mean squared norm. The choices
may be classically correlated across sites and are independent of
the words. For the rule \eqref{predictor},
\begin{equation}\label{price}
 \boxed{\quad\max_{\mathrm{laws}}\min_{v\ne0}\Gamma(v)
    =\frac1{m^2}\left(\frac{2(d^n+1)}{(d+1)^n}-1\right).\quad}
\end{equation}
Independent uniform pure states attain the maximum, and finite
local ensembles suffice.
\end{theorem}
\begin{proof}
Write $a=1/d$ and $p_j=\Tr(\rho_j^2)\in[a,1]$. The squared length
of $Y_0$ in the sector traceless on every wire is
$\prod_j(p_j-a)$, whereas its total squared length is
$\prod_j p_j-a^n$. We have
\[
       (1-a^n)\prod_j(p_j-a)
              \le(1-a)^n\left(\prod_jp_j-a^n\right).
\]
Both sides are affine in each variable separately. At the all-ones
vertex they agree and at every other vertex the left side vanishes.
Average and use the minimum Rayleigh quotient on the fully traceless
sector of dimension $(d^2-1)^n$ to obtain
\[
 \lambda_{\min}(S/\Tr S)
    \le\frac{(1-a)^n}{(d^2-1)^n(1-a^n)}
    =\frac1{(d+1)^n(d^n-1)}.
\]
For a Haar-distributed pure state the uncentred moment is scalar on each of
the identity and traceless spaces by conjugation invariance. The
identity component has squared norm $1/d$, and the total squared
norm is one. Thus its two eigenvalues are $1/d$ and $1/[d(d+1)]$.
Independence multiplies these eigenvalues. Removing the all-scalar
component leaves trace $1-d^{-n}$ and the smallest eigenvalue on
the fully traceless sector, attaining the bound. The moment is in
the convex hull of the compact set of pure-state outer products,
so Carath\'eodory's theorem gives a finite law. Substitution into
\eqref{gainform} proves \eqref{price}.
\end{proof}

For qubits the optimum multiplied by $m^2$ is $1/9$ at width two
and $-1/3$ at width three. For every fixed $d$ it becomes negative
at large widths. The restriction is on the reference and prediction
rule, including its coefficient. Other statistical estimators are outside this bound. Signed differences applied to data restore the scaled
value one at every width.

\subsection{Rigidity of a common source across widths}
\begin{proposition}[Positive gain forces isotropy]\label{rigidity}
Use the averaging in Lemma~\ref{moment} but allow an alternative
fixed local law of normalized states or half differences, with
uncentred moment $M'$. Use independent copies in \eqref{ref} with
a fixed, possibly different, normalized blank $\sigma$ in the
subtraction. If the gain is positive in every nonzero direction
at an unbounded set of widths, then $M'=\gamma I$ with $\gamma>0$.
Conversely this identity suffices for positive gain at every width.
If the only normalized draw is $\sigma$, isotropy also forces
$\sigma=I/d$ and the gain is optimal. More precisely, along widths
where the gain is defined, $m^2\min_{v\ne0}\Gamma(v)$ converges
to $1$ for a positive scalar moment and to $-1$ for a nonscalar
moment, with the latter rate given in \eqref{rate}.
\end{proposition}
\begin{proof}
Put $D_*=d^2$, $t=\Tr M'$, $r=\|M'\|_{\rm op}$ and
$\mu=\lambda_{\min}(M')$. Set
$P_n=I-\sigma^{\otimes n}u_n$. By \eqref{gainform}, strict gain
at width $n$ requires
\[
 S_n=P_n(M')^{\otimes n}P_n^{\mathsf T},\qquad
 \lambda_{\min}(S_n|_{W_n})>
                   \frac{\Tr S_n}{2(D_*^n-1)}.
\]
We prove a quantitative form. Write $\lambda_2$ for the
second-smallest eigenvalue of $M'$ with multiplicity and choose
orthonormal eigenvectors $y_1,y_2$ for $\mu,\lambda_2$. For $n\ge2$,
\[
 v=2^{-1/2}(y_1\otimes y_2-y_2\otimes y_1)\otimes y_1^{\otimes(n-2)}
\]
is orthogonal to both $I^{\otimes n}$ and $\sigma^{\otimes n}$.
Thus $v\in W_n$, $P_n^{\mathsf T}v=v$ and
$v^{\mathsf T}S_nv=\lambda_2\mu^{n-1}$.
Projecting $P_n$ on the left orthogonally off $\sigma^{\otimes n}$
removes its subtraction term and can only decrease the second
moment trace. This gives
\[
 \Tr S_n\ge t^n-r^n\ge t^{n-1}(t-r)
                         \ge (D_*-2)\lambda_2 t^{n-1}.
\]
Write $g_n=m^2\min_{v\ne0}\Gamma(v)$, $m=D_*^n-1$. Whenever
$\Tr S_n>0$, \eqref{gainform} yields
\begin{equation}\label{rate}
  0\le 1+g_n
       \le \frac{2D_*}{D_*-2}(1-D_*^{-n})
                        \left(\frac{D_*\mu}{t}\right)^{n-1}.
\end{equation}
If $\lambda_2=0$ the test vector already gives $1+g_n=0$.
For a nonscalar $M'$ the smallest eigenvalue is strictly below
the mean. Hence $g_n$ approaches $-1$ exponentially along any
unbounded sequence of defined gains, proving necessity.

Conversely let $M'=\gamma I$, $\gamma>0$. Put $a=d^n$,
$p=\Tr(\sigma^2)$ and $w=\sigma^{\otimes n}-I/a$.
On $W_n$, $S_n=\gamma^n(I+a ww^{\mathsf T})$. Its smallest
eigenvalue is $\gamma^n$ and its trace is
$\gamma^n(a^2-2+a p^n)$. Consequently
\[
                 g_n=\frac{a^2-a p^n}{a^2-2+a p^n}
                       \ge\frac{a}{a+2}>0 .
\]
Here $p\le1$ and $g_n\le1$ by Theorem~\ref{gain}, so $g_n\to1$.
If only $\sigma$ has nonzero normalization, the identity
$M'u^{\mathsf T}=\Pr(\xi=\sigma)\sigma$ forces $\sigma=I/d$,
attaining equality $g_n=1$ at every width.
\end{proof}

\Needspace{16\baselineskip}
\section{Conclusion}

Nonnegative initial derivatives for all joint scores rule out first-order
transfer from the product span into hidden directions. A negative
derivative alone cannot diagnose such transfer, since dissipation within
the visible space can also cause a loss. For a semigroup, invariance of
the span under the generator persists for all times. Preparation spanning then promotes this statement to
local tomography. The same second moment fixes a metric in which a
contact conditioned on one extra wire supplies adjoint pairs of
infinitesimal transformations. This is the link between a source
calibration and the geometry of the state cone.

Two positive delays of irrational ratio suffice to check the pair
conditions exactly. The example in Section~\ref{alias} shows why
this does not give uniform error control at finite precision.
Local mixing requires only joint real irreducibility on differences.
The ability to erase all but one contrast follows under the remaining
conditions. Also, reproducing the replay moment at one sufficiently
small delay is a statement about averages. Exact realization of the
instruments uses continuously selectable positive times and the
readable bit. The finite sign test addresses an already calibrated
pair, while preparation spanning across widths is an independent
physical assumption.

\paragraph{Reproducibility.}
The source includes exact arithmetic checks for the two-level contacts,
the commutants at widths one and two, the replay averages, the two
values following \eqref{price}, the joint score \eqref{edgedrift},
the $63$-dimensional Lie algebra at $\lambda=1$ in \eqref{edgeham},
the qutrit return conditions, a finite frame, the sampled
unitary in \eqref{aliasgate}, and a nonscalar moment in \eqref{rate}.
They are illustrative and independent of the general proofs.
To run them, take the lines between \texttt{BEGIN CHECKS} and
\texttt{END CHECKS} after the end of the document, strip the leading
percent sign and one space from each line, and run with Python~3
and SymPy.

\paragraph{AI use disclosure.}
ChatGPT (OpenAI) assisted with mathematical arguments, examples,
literature searches, drafting, verification code and \LaTeX{} preparation.

\begingroup
\small
\raggedright
\fontsize{10}{12.5}\selectfont

\endgroup
\end{document}